\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\PassOptionsToPackage{colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!60!black}{hyperref}
\usepackage{orcidlink}

\theoremstyle{plain}
\newtheorem{proposition}{Proposition}[section]

\theoremstyle{definition}

\newcommand{\SB}{\mathrm{SB}}
\newcommand{\SLie}{\mathrm{SLe}}
\newcommand{\Le}{\mathrm{Le}}
\newcommand{\B}{\mathrm{B}}
\newcommand{\M}{\mathrm{M}}
\newcommand{\SM}{\mathrm{SM}}
\newcommand{\dd}{\partial}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ann}{\operatorname{Ann}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}

\title[Corrections to Kornyak's Cohomology Computations]{From Cycle Coordinates to Cocycle Representatives:\\
Corrections to Kornyak's \emph{Computation of Cohomology of Lie Superalgebras of Vector Fields}}

\author[Ivan Pavlov]{Ivan Pavlov\,\orcidlink{0009-0007-8035-9871}}

\hypersetup{pdftitle={From Cycle Coordinates to Cocycle Representatives: Corrections to Kornyak's Computation of Cohomology of Lie Superalgebras of Vector Fields}}
\date{}

\begin{document}

\begin{abstract}
For trivial coefficients, the free coordinates in Kornyak's elimination algorithm evaluate cocycles on homology cycles. We recover normalized cocycle representatives and show by example why copying the cycle coefficients into the dual basis can fail. We determine the continuous cohomology rings of all six rank-one Buttin and odd-contact algebras in characteristic zero. In the special contact case a Weil algebra filtration accounts for exactly the two infinite families observed computationally. We also correct the differential, the argument for central insertions, one entry in Kornyak's Table~1, a sign in $\SLie(2)$, boundary formulas in rank three, and the odd-variable change of coordinates in the Poisson bracket.
\end{abstract}

\maketitle

\section{Introduction}

Kornyak~\cite{K} described an algorithm for computing the cohomology of Lie superalgebras and illustrated it with the Buttin algebras $\B(n),\SB(n)$, their quotients $\Le(n),\SLie(n)$, and the odd-contact algebras $\M(n),\SM(n)$. We refer throughout to the equations, step numbers and sample output of the arXiv text. Our analysis concerns the published description and examples. The original C implementation is outside the scope of this note.

The distinction between a cohomology coordinate (a functional evaluating cocycles on a cycle) and a cocycle representative matters even when the cohomology group is one-dimensional. In $\SM(1)$ the first displayed formula for $a^3_1$ evaluates an unknown cocycle on a cycle. Copying its coefficients into the dual word basis gives a cochain whose differential takes the value $-2$ on a particular word (Section~\ref{sec:smtest}). The elimination still gives the correct dimension for the stated complex. Section~\ref{sec:reconstruct} explains how to recover a representative, which is needed, for example, to compute cup products.

Sections~\ref{sec:diff}--\ref{sec:special} treat the differential, the role of the odd center, and the rank-one Buttin series. In particular, the asterisk at $(k,g)=(3,1)$ in Kornyak's Table~1 counts a descendant as a new family. Sections~\ref{sec:contact} and~\ref{sec:examples} determine the two rank-one contact rings in all degrees and correct the sign of the last displayed alternative for $a^5_0$ in $\SLie(2)$. Section~\ref{sec:sb3} supplies missing index restrictions for $\SB(3)$, resolves its singular bracket formulas, and corrects the odd-variable transformation in the Poisson bracket.

\section{Coordinates and representatives in Steps 6 and 7}\label{sec:reconstruct}

Fix a cochain degree $k$, parity, and grade such that the homogeneous components of the cochain complex over a field $\K$ are finite-dimensional. Write the relevant part as
\[
 C^{k-1} \xrightarrow{\,b\,} V = C^k \xrightarrow{\,D\,} C^{k+1},
 \qquad B^k = \im b, \quad Z^k = \ker D, \quad Db = 0.
\]
In the notation of~\cite[\S3, Step~6]{K}, the matrix $D$ is denoted $\mathbf{Z}$, and the coboundary subspace $B^k$ is given parametrically by $x = bt$.

Eliminating the parameter vector $t$ from $x = bt$ produces a homogeneous linear system $Rx = 0$ (denoted $\mathbf{B}x = 0$ in~\cite{K}). Retaining a maximal linearly independent set of rows of $R$, we have $\ker R = B^k$ and $R$ maps $V$ surjectively onto its target space $Y = \K^{\rk R} \cong V/B^k$. Because $D$ vanishes on $B^k = \ker R$, there is a unique matrix $A$ such that $D = AR$. Setting $y = Rx$, the equation $Dx = 0$ becomes $Ay = 0$, and the map $[x] \mapsto Rx$ induces an isomorphism $H^k = Z^k/B^k \xrightarrow{\,\sim\,} \ker A$, with
\[
 \dim H^k = \rk R - \rk D.
\]
The quotient formula at the end of Step~6 in~\cite{K} can be made precise by the exact sequence
\[
 0 \longrightarrow Z^k/B^k \longrightarrow V/B^k \longrightarrow V/Z^k \longrightarrow 0,
\]
where the last nonzero arrow is the natural projection. Because $V/Z^k$ is a quotient of $V/B^k$ rather than a subspace, Kornyak's iterated quotient $(V/B^k)/(V/Z^k)$ is not defined without choosing a splitting of this sequence.

\subsection{The dual (homology) interpretation}

Row-reducing the system $Ay = 0$ partitions the coordinates of $y = Rx$ into pivot (dependent) coordinates and free (parametric) coordinates. Each free coordinate $y_i$ is given by a linear functional $x \mapsto R_i x$, where $R_i$ is the $i$-th row of $R$. Because every row of $R$ vanishes on $B^k$, these functionals are well-defined on $H^k$ and form a basis of the dual space
\[
 (H^k)^* \simeq \ann(B^k)/\ann(Z^k) = \ker b^{\mathsf{T}} / \im D^{\mathsf{T}}.
\]
For trivial coefficients $M = \K$, the evaluation pairing $\langle df, c \rangle = \langle f, \dd c \rangle$ identifies $\ker b^{\mathsf{T}} / \im D^{\mathsf{T}}$ with the Lie superalgebra \emph{homology} $H_k(L; \K)$. This gives the following interpretation of the output.
\begin{itemize}
 \item Each free row from Step~6, written in Step~7 as a linear combination of evaluations $C(a_1,\dots,a_k)$, specifies a cycle $c\in Z_k$. Its value on a cocycle is a coordinate of the cohomology class.
 \item Two printed expressions agree on all cocycles precisely when their difference is a homology boundary (a linear combination of rows of $D$).
 \item Rescaling a nonbounding cycle by a nonzero scalar preserves the line it spans in homology and changes the normalization of the corresponding coordinate.
\end{itemize}

\subsection{Reconstructing cocycle representatives}

To recover genuine cocycle representatives from the output of Step~6, collect the rows $R_i$ corresponding to the free coordinates of $Ay = 0$ into a matrix $F$ of size $(\dim H^k) \times \dim V$. The induced map $[x] \mapsto Fx$ is an isomorphism $H^k \xrightarrow{\sim} \K^{\dim H^k}$. Therefore, for each standard basis vector $e_j \in \K^{\dim H^k}$, the linear system
\begin{equation}\label{eq:solve}
 D x_j = 0, \qquad F x_j = e_j
\end{equation}
is consistent, and any two solutions for the same $j$ differ by a coboundary in $B^k$. Writing $r=\dim H^k$, the resulting cocycles $x_1, \dots, x_r \in Z^k$ represent the basis of $H^k$ dual to the free cycle functionals in $F$.

For trivial coefficients, the coordinates of a cup product $[x_i] \smile [x_j] \in H^{k+\ell}$ in the reconstructed basis are obtained by applying the free-row matrix in the product degree, namely
\[
 F_{k+\ell}(x_i \smile x_j).
\]
Equivalently, one may work entirely in homology and dualize the coalgebra coproduct induced by the diagonal map on chains. By contrast, taking the exterior product of arbitrary homology cycle representatives does not generally produce a cycle---even for two $1$-cycles $a, b$, one has $\dd(a \wedge b) = -[a, b]$, which need not vanish.

\section{The differential, weights and central elements}\label{sec:diff}

\subsection{Super Chevalley--Eilenberg differential}

For background see Fuks~\cite{F}. In this section assume $\operatorname{char}\K\ne 2$. Let $L = L_{\bar{0}} \oplus L_{\bar{1}}$ be a Lie superalgebra over $\K$ and $M = M_{\bar{0}} \oplus M_{\bar{1}}$ an $L$-module with an even action. We consider super skew-symmetric $k$-cochains $C^k(L; M) = \operatorname{Hom}(\Lambda_s^k L, M)$ of both parities, where swapping two adjacent arguments $a, b$ introduces the sign $-(-1)^{|a||b|}$ (so cochains are symmetric in adjacent odd arguments and antisymmetric in all other adjacent pairs).

For a homogeneous $k$-cochain $f$ of parity $s \in \Z_2$, write $p_i = |a_i|$ and $P_i = \sum_{r < i} p_r$. Let $a_{\widehat{i}}$ denote the tuple $(a_0,\dots,a_k)$ with $a_i$ omitted, and let $a_{ij}$ ($i < j$) denote the tuple obtained by replacing $a_i$ with $[a_i, a_j]$ and omitting $a_j$. Indexing arguments from $0$ to $k$, one standard convention for the Chevalley--Eilenberg differential~\cite{SZ} is
\begin{equation}\label{eq:d}
\begin{split}
 (df)(a_0,\ldots,a_k)
 &= \sum_{i=0}^k (-1)^{i + p_i(s + P_i)}\, a_i \cdot f(a_{\widehat{i}}) \\
 &\quad + \sum_{0 \le i < j \le k} (-1)^{j + p_j \sum_{i < r < j} p_r}\, f(a_{ij}).
\end{split}
\end{equation}
Conceptually, the action sign comes from moving $a_i$ to the front and past $f$, while the bracket sign comes from moving $a_j$ past $a_{i+1}, \dots, a_{j-1}$ so that it sits next to $a_i$, together with the ordinary alternating sign. In $d^2 f$, disjoint pairs cancel directly, double module actions combine via the supermodule identity, and nested brackets cancel by the super Jacobi identity.

\subsection{Comparison with the five-term formula in \texorpdfstring{\cite[\S1]{K}}{Section 1 of Kornyak}}

When the inputs are ordered with even elements $e_0, \dots, e_q$ followed by odd elements $O_{q+1}, \dots, O_k$, equation~\eqref{eq:d} gives three bracket sums and two action sums.
\begin{itemize}
 \item For the even--even, mixed even--odd, and odd--odd bracket terms, the respective signs, before any further reordering, are $(-1)^j$, $(-1)^{q+1}$, and $(-1)^{i+1}$. In~\cite[\S1]{K}, the third (odd--odd) sum mistakenly places $(-1)^{i+1}$ \emph{outside} the outer sum and starts the inner sum at $j=q+2$. The correct range is $q+1 \le i < j \le k$ with $(-1)^{i+1}$ inside the sum over $i$. Moreover, in both the mixed and odd--odd sums, the bracket changes parity, so the resulting argument tuples must be evaluated using the full super skew-symmetry rule on arbitrary argument orderings.
 \item For the even and odd module-action terms, equation~\eqref{eq:d} gives signs $(-1)^i$ and $(-1)^{q+1+s}$, respectively. For even cochains ($s = 0$), these are the \emph{negatives} of the signs $(-1)^{i+1}$ and $(-1)^q$ printed in~\cite[\S1]{K}. For example, with the printed signs $(d^2m)(a,b)=2[a,b]m$ for even $a,b$ and an even $0$-cochain $m$. This is nonzero for the adjoint module of the ordinary Lie algebra $[a,b]=b$ with $m=a$. (Trivial coefficients suppress the action terms, which is why this sign error did not affect the computations in~\cite[\S4]{K}, though the indexing error in the odd--odd sum still applies.)
\end{itemize}
Also in~\cite[\S1]{K}, the assertion that all basis elements of $M$ are nontrivial $0$-cocycles holds only for a trivial action; in general $H^0(L;M) = \ker d^0 = M^L$ consists of the $L$-invariants. Our convention gives the coadjoint action $(a \cdot \lambda)(b) = -(-1)^{|a||\lambda|} \lambda([a, b])$.

\subsection{Internal grading elements and positive characteristic}

For any even element $h \in L_{\bar{0}}$, interior multiplication $\iota_h$ (inserting $h$ in the first argument slot) satisfies the Cartan homotopy identity
\[
 d\iota_h + \iota_h d = \mathcal{L}_h,
\]
where $\mathcal{L}_h$ acts on $f \in C^k(L; M)$ by the action of $h$ on the output minus the sum of its adjoint actions on the inputs. On any homogeneous block where $\mathcal{L}_h$ acts as multiplication by a nonzero scalar $\lambda \in \K^\times$, the operator $\lambda^{-1} \iota_h$ is a contracting homotopy, so the cohomology of that block vanishes.

A grading by itself does not force vanishing; Cartan's homotopy requires an internal grading element acting with nonzero eigenvalue in $\K$ on every block to be discarded. When working over a field of prime characteristic $p$ (which~\cite[\S3]{K} explicitly supports), every integer weight divisible by $p$ has eigenvalue $0 \in \K$ and therefore survives the homotopy test. For instance, take the integral Lie algebra on two even elements with $[h,v]=pv$ and grades $0,p$. Modulo $p$ the dual functional $v^*$ is closed and non-exact in input grade $p$.

\subsection{Central elements and powers of odd classes}

For trivial coefficients $\K$, a $1$-cochain $\lambda \in L^*$ satisfies $(d\lambda)(a, b) = -\lambda([a, b])$. Consequently, in the algebraic dual a closed functional taking value $1$ on $z\in Z(L)$ exists exactly when $z\notin[L,L]$. For the continuous dual one uses the closure of $[L,L]$ in the jet topology.

In~\cite[\S1]{K}, it is claimed that for any central element $z$ and cocycle $C^k$, $C^k \wedge C^1(z)$ is a cocycle because ``$dC(a, z) \sim C([z, a]) = 0$.'' The corresponding statements for cochains and chains differ.
\begin{itemize}
 \item In \emph{cohomology}, the claim fails whenever $z \in [L, L]$. For example, in $\B(1)$ the constant $1$ is central, yet $[X, x] = -1$, so the dual functional $1^*$ satisfies $d(1^*)(X, x) = 1 \neq 0$ and is not a cocycle.
 \item In \emph{homology}, centrality does indeed imply $\dd(c \wedge z) = (\dd c) \wedge z$, so appending $z$ to any cycle produces a cycle. However, this cycle can still be a boundary---for example, $\dd(X \wedge x) = 1$ in $\B(1)$.
\end{itemize}

For the examples below the following sufficient criterion avoids any inference from centrality alone. We use the unnormalized shuffle product, summing over shuffles with the super-exterior permutation sign and evaluating the two factors in order. With cohomological degree $a$ and parity $s$ for the first factor and $b,t$ for the second, the commutation sign is $(-1)^{ab+st}$. The differential has degree one and parity zero.

\begin{proposition}\label{prop:odd-powers}
Let $v \in L_{\bar{1}}$ be an odd element satisfying $[v, v] = 0$, and suppose there exists a closed $1$-cochain $\lambda \in Z^1(L; \K)$ with $\lambda(v) = 1$. Then for every $r \ge 1$, the chain $v^r$ is a homology $r$-cycle, and the $r$-th shuffle power $\lambda^r \in Z^r(L; \K)$ satisfies $\lambda^r(v^r) = r!$. In particular, if $\operatorname{char}\K = 0$, then $[\lambda^r] \neq 0$ in $H^r(L; \K)$ for all $r \ge 1$.
\end{proposition}

\begin{proof}
Every term of $\dd(v^r)$ contains $[v,v]$. Each of the $r!$ shuffles of the one-cochains contributes $1$, and a coboundary pairs to zero with every cycle.
\end{proof}

\section{Buttin algebras and the extension by constants}\label{sec:buttin}

From this section onward, we assume $\operatorname{char}\K = 0$ and trivial coefficients $M = \K$. We work grade by grade on polynomial generating functions---equivalently, continuous (finite-jet) cochains on formal power series in the jet topology. Following~\cite{K}, the subscript $g$ on $H^k_g$ denotes the \emph{sum of the grades of the $k$ inputs} (so an element $h$ inducing that grading acts with weight $-g$ on the dual cochain). Direct sums over $g$ describe graded cochains, whereas unrestricted algebraic duals may require direct products.

\subsection{Generating functions and word coordinates}

We recall the conventions of~\cite[\S2]{K} to fix the signs in the examples. The $x_i$ are even and $X_i,T$ odd. Use left derivatives in the odd variables. A homogeneous generating function of parity $p(f)$ has Lie parity $|f|=p(f)+1\bmod 2$. Put
\[
 \Delta=\sum_i\dd_{x_i}\dd_{X_i},\quad
 \mathcal E=\sum_i(x_i\dd_{x_i}+X_i\dd_{X_i}),\qquad \delta=2-\mathcal E .
\]
The Buttin algebra uses functions independent of $T$, and the contact algebra also allows $T$. Their brackets are
\begin{align*}
 \{f,g\}_{Bb}&=\sum_i\big((\dd_{x_i}f)(\dd_{X_i}g)
              +(-1)^{p(f)}(\dd_{X_i}f)(\dd_{x_i}g)\big),\\
 \{f,g\}_{Mb}&=(\delta f)\dd_Tg+(-1)^{p(f)}(\dd_Tf)\delta g-\{f,g\}_{Bb}.
\end{align*}
The special algebras $\SB(n)$ and $\SM(n)$ are the full kernels of $\Delta$ in $\B(n)$ and of $(1-\mathcal E)\dd_T-\Delta$ in $\M(n)$. Quotienting $\B(n)$ and $\SB(n)$ by the constants gives $\Le(n)$ and $\SLie(n)$. The input grade of $T^c x^\alpha X^\beta$ is $|\alpha|-|\beta|$. Because $|\beta|\le n$ on each factor, fixing the cochain degree $k$ and total grade $g$ bounds the total $x$-degree by $g+kn$, so every homogeneous block is finite-dimensional. We omit a term with zero coefficient before interpreting any negative exponent or index.

We write juxtaposition of basis elements for their super-exterior product in the chain complex $\Lambda_s^* L$. For any ordered basis word $w$, let $\eps[w]$ denote the dual cochain taking value $1$ on $w$ and $0$ on all other ordered basis words, extended to arbitrary argument orderings by the super skew-symmetry rule. In particular, $\eps[v^r](v, \dots, v) = 1$ for an odd basis element $v$, avoiding factorial ambiguities. In the output of~\cite{K}, $C(w)$ evaluates an unknown cocycle $C$ on the chain $w$.

\subsection{Complete computation for \texorpdfstring{$\B(1)$}{B(1)} and \texorpdfstring{$\Le(1)$}{Le(1)}}

For $\B(1)$ (\cite[\S4.1.1]{K}), let $E_i = x^i X$ (even) and $V_i = x^i$ (odd) for $i \ge 0$. The entry $g(E_i)=i+1$ in~\cite[\S4.1.1]{K} is a typographical error. With $g(x)=1$ and $g(X)=-1$, the grades compatible with the brackets
\[
 [E_i, E_j] = (i - j) E_{i+j-1}, \qquad [E_i, V_j] = -j V_{i+j-1}
\]
are $g(E_i) = i - 1$ and $g(V_i) = i$. The element $-E_1$ acts as an internal grading element for this grading, so all cohomology is concentrated in grade $0$.

Since the boundary operator $\dd$ preserves the number $m$ of odd factors $V_i$, the grade-$0$ chain complex splits into finite blocks indexed by $m \ge 0$. Because $E_0$ is the unique basis element of negative grade ($-1$) and is even (hence appears at most once in any word), the only grade-$0$ words for $m \ge 1$ are built from $P = V_0^m$ and $Q = V_1 V_0^{m-1}$. Using~\eqref{eq:d}, the grade-$0$ block for fixed $m\ge1$ has the following boundaries.
\begin{center}
\begin{tabular}{@{}ccl@{}}
 \toprule
 Degree & Ordered basis words & Respective boundaries under $\dd$ \\
 \midrule
 $m$   & $P$               & $0$ \\
 $m+1$ & $E_1 P,\; E_0 Q$  & $0,\; P$ \\
 $m+2$ & $E_0 E_1 Q,\; E_0 E_2 P$ & $E_1 P,\; 2 E_1 P$ \\
 $m+3$ & $E_0 E_1 E_2 P$   & $0$ \\
 \bottomrule
\end{tabular}
\end{center}
For $m=0$ drop the words involving $Q$ and take $P$ to be the empty word. In degrees zero through three one gets
\[
 \varnothing,\qquad E_1,\qquad E_0E_2,\qquad E_0E_1E_2.
\]
The only nonzero boundary is $\dd(E_0E_2)=2E_1$, so neither degree one nor degree two contributes in this block.

Dualizing the surviving homology lines gives the following basis of positive-degree cohomology for $\B(1)$.
\[
 \eps[E_0 E_1 E_2 V_0^m] \quad (m \ge 0), \qquad
 \eps[E_0 E_1 V_1 V_0^{m-1}] \quad (m \ge 1).
\]
Notice that $\eps[E_0 E_1 V_1 V_0^{m-1}]$ pairs to $1$ with the cycle $E_0 E_1 Q - \tfrac{1}{2} E_0 E_2 P$, explaining the coefficient $-\tfrac{1}{2}$ in the printed $b^3 = C(X, xX, x) - \tfrac{1}{2} C(X, x^2 X, 1)$ of~\cite[\S4.1.1]{K}. Appending factors of the central element $V_0 = 1$ to the two generating cycles accounts for both infinite families in homology; on the cochain side, however, $1^*$ is not closed and does not define a cohomology class.

Passing to the quotient $\Le(1) = \B(1)/\langle 1 \rangle$ deletes $V_0$ and takes brackets modulo constants. Only the $m = 0$ block and the two words $E_0 V_1$ and $E_0 E_1 V_1$ survive, giving the complete positive-degree cohomology basis
\[
 \eps[E_0 V_1], \qquad \eps[E_0 E_1 V_1], \qquad \eps[E_0 E_1 E_2].
\]
In both $\B(1)$ and $\Le(1)$, every positive-degree representative contains the even factor $E_0$, so all cup products of positive-degree classes vanish.

\subsection{Two general families in higher rank \texorpdfstring{$n \ge 1$}{n >= 1}}

For both $\Le(n) = \B(n)/\langle 1 \rangle$ and $\SLie(n) = \SB(n)/\langle 1 \rangle$ (\cite[\S4.1]{K}), let $\sigma$ be the linear section lifting each quotient element to the unique generating function with zero constant term. The $2$-cochain
\[
 \omega(a, b) = -\operatorname{const}\bigl([\sigma a, \sigma b]\bigr)
\]
is closed by the Jacobi identity and centrality of constants, and satisfies $\omega(X_i, x_i) = 1$ for every $1 \le i \le n$. Since $X_i$ and $x_i$ commute in the quotient, each pair $(X_i, x_i)$ is a $2$-cycle pairing to $1$ with $\omega$; moreover, for $i \neq j$ the element $x_i X_j \in \ker\Delta$ gives $\dd(x_i X_j \wedge X_i \wedge x_j) = X_i \wedge x_i - X_j \wedge x_j$, so all $n$ pairs represent the same homology class, matching $a^2_0$ in~\cite[\S4.1]{K}.

Similarly, let $\chi$ on $\SB(n)$ or $\SLie(n)$ extract the coefficient of $X_1\cdots X_n$ at $x=0$. This character is closed since for any two $\Delta$-closed generating functions $f, g$, one checks directly that
\[
 \{f, g\}_{Bb} = (-1)^{p(f)} \Delta(fg),
\]
where $p(f)$ is the function parity of $f$. Because $\Delta$ lowers the degree in the odd variables by $1$, no bracket can contain a term of odd-variable degree $n$. When $n$ is even, $X_1 \cdots X_n$ represents an odd, self-commuting element of the Lie superalgebra, so Proposition~\ref{prop:odd-powers} applies and produces nontrivial powers in all degrees.

\section{The special Buttin algebras in rank one and Table~1}\label{sec:special}

For $\SB(1)$ (\cite[\S4.1.3]{K}), write $E = X$ (even, grade $-1$) and $V_j = x^j$ (odd, grade $j$) for $j \ge 0$. The elements $V_j$ span an odd abelian ideal $W$, and the only nonzero brackets are $[E, V_j] = -j V_{j-1}$. Passing to $\SLie(1) = \SB(1)/\langle 1 \rangle$ sets $\bar{V}_0 = 0$. Comparing brackets immediately shows that the linear map
\[
 \SB(1) \xrightarrow{\;\sim\;} \SLie(1), \qquad
 E \longmapsto E, \quad V_j \longmapsto \frac{\bar{V}_{j+1}}{j+1} \quad (j \ge 0),
\]
is an isomorphism of Lie superalgebras (distinct from the quotient projection). On any chain word containing $m$ odd factors, this isomorphism increases the input grade by $m$.

\subsection{Exact Hilbert series via a two-term complex}

Identify $\Sym^m W$ with the space of symmetric polynomials in $t_1, \dots, t_m$ by sending each basis word $V_{j_1} \cdots V_{j_m}$ to the average of $t_1^{j_1} \cdots t_m^{j_m}$ over all permutations of $\{1, \dots, m\}$. For each fixed $m \ge 0$, the chain complex of $\SB(1)$ reduces to a two-term complex
\[
 E\,\Sym^m W \xrightarrow{\;\dd\;} \Sym^m W,
 \qquad \dd(E f) = \sum_{i=1}^m \frac{\partial f}{\partial t_i}.
\]

\begin{proposition}\label{prop:SB1}
For every $m \ge 0$, the cohomology of $\SB(1)$ and $\SLie(1)$ satisfies
\[
 \sum_{d \ge 0} \dim H^{m+1}_{d-1}(\SB(1))\, q^d
 = \sum_{d \ge 0} \dim H^{m+1}_{d+m-1}(\SLie(1))\, q^d
 = \prod_{r=2}^{m} (1 - q^r)^{-1},
\]
with the empty product for $m \in \{0, 1\}$ understood as $1$. Moreover, all cup products of positive-degree cohomology classes vanish.
\end{proposition}

\begin{proof}
For $m = 0$, the differential vanishes. The unit spans $H^0_0$ and $\eps[E]$ spans $H^1_{-1}$. For $m \ge 1$, introduce the average coordinate $u = \frac{1}{m}\sum_{i=1}^m t_i$ and centered variables $s_i = t_i - u$ (so $\sum_{i=1}^m s_i = 0$). Because the elementary symmetric polynomials in $t_1, \dots, t_m$ relate triangularly to $u, e_2(s), \dots, e_m(s)$, the ring of symmetric polynomials in $t_1, \dots, t_m$ is freely generated by $u, e_2(s), \dots, e_m(s)$. Under this change of variables, $\dd = \partial_u$, which is surjective with kernel $\K[e_2(s), \dots, e_m(s)]$. Since $e_r(s)$ is homogeneous of degree $r$, the Hilbert series of $\ker \dd$ is $\prod_{r=2}^m (1 - q^r)^{-1}$, where polynomial degree $d$ corresponds to grade $g = d - 1$ because $g(E) = -1$. Applying the grade-shifting isomorphism $\SB(1) \cong \SLie(1)$ gives the second equality. Finally, since $\dd : E\,\Sym^m W \to \Sym^m W$ is surjective for all $m \ge 1$, its transpose $d$ is injective on $(\Sym^m W)^*$; hence every positive-degree cocycle is supported on words containing the even element $E$, and all positive-degree cup products vanish already at the cochain level.
\end{proof}

For $m = 2$, the kernel of $\dd$ in degree $2r$ ($r \ge 1$) is spanned by $\tfrac{1}{2}(t_1 - t_2)^{2r}$, which reproduces the binomial coefficients of the cycles $a^3_{2r-1}$ in~\cite[\S4.1.3]{K}. Since the coefficient of $V_0 V_{2r}$ in this cycle is $1$, the single dual cochain $\eps[E V_0 V_{2r}]$ is a normalized cocycle representative.

\subsection{Corrected Table~1}

On the cycle spaces containing $E$, appending the central element $V_0 = 1$ corresponds to multiplication by the polynomial generator $V_0$ in $\Sym^* W = \K[V_0, V_1, \dots]$, which is injective, and there are no boundaries in these degrees. Subtracting the Hilbert series for $m - 1$ from that for $m$ therefore counts the number of \emph{new} homology families in degree $k = m + 1$ modulo central insertions. The difference is
\[
 \prod_{r=2}^{m} (1 - q^r)^{-1} - \prod_{r=2}^{m-1} (1 - q^r)^{-1}
 = \frac{q^m}{\prod_{r=2}^{m} (1 - q^r)} \qquad (m \ge 2).
\]
The initial cases are one family generated by $E$ at $m=0$ and no new family at $m=1$. For $m\ge2$ the coefficient of $q^d$ counts partitions of $d = g + 1$ whose largest part is $m = k - 1$ and all parts are at least $2$. For $\SLie(1)$, the same counts shift right by $m = k - 1$ grades.

In~\cite[Table~1]{K}, the entry at $(k, g) = (3, 1)$ is marked with an asterisk as a generator for $\SLie(1)$. There is a nonzero class here, but the asterisk should be removed. Under the quotient projection $\SB(1) \to \SLie(1)$, the cycle $a^3_1 = E V_0 V_2 - E V_1^2$ maps to $-E \bar{V}_1^2$, which is merely the descendant of the generator $E$ obtained by inserting the central element $\bar{V}_1 = x$ of $\SLie(1)$ twice. Removing this single asterisk yields the corrected multiplicity table below (Table~\ref{tab:SB1}).

\begin{table}[ht]
\centering
\caption{Multiplicities of new homology families (modulo central insertions) for $\SB(1)$ in degrees $k \le 10$ and grades $g \le 10$. Blank cells are zero. A superscript asterisk indicates the presence of a new $\SLie(1)$ family. Within the displayed range every starred cell has $\SLie(1)$ multiplicity $1$. Note that this table counts homology families, whereas every positive-degree cohomology basis element is indecomposable.}
\label{tab:SB1}
\small
\begin{tabular}{@{}c*{12}{c}@{}}
\toprule
$k \backslash g$ & $-1$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ \\
\midrule
$1$  & $1^*$ & & & & & & & & & & & \\
$2$  & & & & & & & & & & & & \\
$3$  & & & $1$ & & $1^*$ & & $1^*$ & & $1^*$ & & $1^*$ & \\
$4$  & & & & $1$ & & $1$ & $1^*$ & $1$ & $1^*$ & $2^*$ & $1^*$ & $2^*$ \\
$5$  & & & & & $1$ & & $1$ & $1$ & $2^*$ & $1$ & $3^*$ & $2^*$ \\
$6$  & & & & & & $1$ & & $1$ & $1$ & $2$ & $2^*$ & $3$ \\
$7$  & & & & & & & $1$ & & $1$ & $1$ & $2$ & $2$ \\
$8$  & & & & & & & & $1$ & & $1$ & $1$ & $2$ \\
$9$  & & & & & & & & & $1$ & & $1$ & $1$ \\
$10$ & & & & & & & & & & $1$ & & $1$ \\
\bottomrule
\end{tabular}
\end{table}

\section{The special contact algebra in rank one}\label{sec:contact}

For the special odd-contact superalgebra $\SM(1)$ (\cite[\S4.1.4]{K}), write $E_i = i x^{i-1} T + (2 - i) x^i X$ (even), $U = TX$ (odd, denoted $O^1$ in~\cite{K}), and $V_i = x^i$ (odd, denoted $O^2_i$ in~\cite{K}) for $i \ge 0$. The nonzero brackets are
\[
 [E_i, E_j] = 2(j - i) E_{i+j-1}, \qquad
 [E_i, V_j] = 2(j - i) V_{i+j-1}, \qquad
 [U, V_i] = E_i.
\]
The remark preceding~\cite[\S4.1.1]{K} overlooks an internal grading with finite-dimensional weight-zero cochain spaces in this case. The element $h = \frac{1}{2} E_1 = \frac{1}{2}(T + xX) \in \SM(1)$ acts diagonally on the entire basis with eigenvalues
\[
 \widetilde{g}(E_i) = \widetilde{g}(V_i) = i - 1, \qquad \widetilde{g}(U) = 0.
\]
Equivalently, $\widetilde{g}$ is obtained by assigning weights $(1, 0, 1)$ to $(x, X, T)$ and subtracting $1$ from each generating function's weight. Since $\widetilde{g} \ge -1$ on every basis element and each $\widetilde{g}$-weight space has dimension at most $3$, any weight-$0$ word of length $k$ involves only elements of weight at most $k - 1$. Thus the weight-$0$ block $C^k_{\widetilde{g}=0}(\SM(1))$ is finite-dimensional for every $k$, and all cohomology of $\SM(1)$ lies in $\widetilde{g} = 0$. Inside this block, Kornyak's original grade $g$ simplifies to $g = \#V - \#U$, forcing $|g| \le k$.

\subsection{Testing the printed expression for \texorpdfstring{$a^3_1$}{a3}}\label{sec:smtest}

The first expression for $a^3_1$ in~\cite[\S4.1.4]{K} is the evaluation functional on the chain $z = E_1 E_2 V_0 - 2 U V_1^2$. One checks that $\dd z = 0$. However, if one reads its coefficients directly as the cochain $f = \eps[E_1 E_2 V_0] - 2\eps[U V_1^2]$, then since
\[
 \dd(E_0 E_1 E_2 V_1) = -2 E_1 E_2 V_0 + 2 E_0 E_1 V_2,
\]
one gets $(df)(E_0, E_1, E_2, V_1) = -2 \neq 0$.

\subsection{Explicit cocycles in all degrees}

The $1$-cochain $\eps[U]$ is closed (no bracket outputs $U$) and pairs to $1$ with the odd self-commuting element $U$, so by Proposition~\ref{prop:odd-powers} its powers yield a nonzero class in every bidegree $(k, g) = (k, -k)$, $k \ge 1$. For the second family observed empirically in~\cite[\S4.1.4]{K}, we give cocycles and dual cycles in every degree $k=m+2\ge3$.

\begin{proposition}\label{prop:SM1-family}
For every integer $m \ge 1$, the cochain
\begin{equation}\label{eq:phi}
 \Phi_m = 4\eps[E_0 E_2 V_1^m] + \eps[U V_1^{m+1}]
\end{equation}
is a nontrivial cocycle of $\SM(1)$ in bidegree $(k, g) = (m + 2, m)$. In particular, $-\tfrac{1}{2}\Phi_1$ and $-\tfrac{3}{4}\Phi_2$ are normalized cocycle representatives for the degree-$3$ and degree-$4$ classes $a^3_1$ and $a^4_2$ in~\cite[\S4.1.4]{K}.
\end{proposition}

\begin{proof}
There are two types of words of length $m+3$ whose boundary can meet the support of $\Phi_m$.
\begin{itemize}
 \item A word with three even inputs whose boundary contains $E_0 E_2 V_1^m$ must be $E_0 E_1 E_2 V_1^m$: hitting $E_0$ or $E_2$ via $[E_i, E_j] = 2(j-i) E_{i+j-1}$ forces the three even indices to be distinct and sum to $3$, while hitting $V_1$ via $[E_i, V_j] = 2(j-i) V_{i+j-1}$ requires $i+j=2$ with $i \neq j$, forcing $i \in \{0,2\}$ and duplicating $E_0$ or $E_2$. The contributions from $[E_0, E_1] = 2E_0$ and $[E_1, E_2] = 2E_2$ cancel identically.
 \item A word with one even input and one $U$ whose boundary hits either term of $\Phi_m$ must be $E_0 U V_2 V_1^m$ or $E_2 U V_0 V_1^m$ (using $[U, V_j] = E_j$ and $[E_i, V_j] = 2(j-i)V_{i+j-1}$). Evaluating $d\Phi_m$ on these two words yields $4 - 4 = 0$ and $-4 + 4 = 0$, respectively.
\end{itemize}
No other words can contribute, so $d\Phi_m = 0$.

To prove that $[\Phi_m] \neq 0$, define chains
\[
 W_i = E_1 E_i V_0^{i-1} V_1^{m-i+1} \quad (2 \le i \le m+1), \qquad
 R_j = E_1 V_j V_0^{j-1} V_1^{m-j} \quad (1 \le j \le m),
\]
with $R_{m+1} = 0$. Expanding the boundary via~\eqref{eq:d} (where the $[E_1, E_i]$ and $[E_1, V_0]$ terms cancel) gives
\[
 \dd W_i = -2i(i-1) R_{i-1} - 2(i-1)(m - i + 1) R_i, \qquad
 \dd(U V_1^{m+1}) = -(m+1) R_1.
\]
Define coefficients recursively by $c_2 = 1$ and
\[
 c_{i+1} = -c_i\, \frac{(i-1)(m - i + 1)}{i(i+1)} \qquad (2 \le i \le m).
\]
All intermediate $R_j$ terms telescope and cancel, leaving
\[
 z_m = \sum_{i=2}^{m+1} c_i W_i - \frac{4}{m+1} U V_1^{m+1}
\]
as a homology cycle ($\dd z_m = 0$). Since no $W_i$ involves $E_0$ or $U$, we have $\Phi_m(z_m) = -\frac{4}{m+1} \neq 0$, so $[\Phi_m]$ is nontrivial in $H^{m+2}_m(\SM(1))$.
\end{proof}

\subsection{Exhaustion of the special contact classes}\label{sec:weil}

\begin{proposition}\label{prop:smring}
Put $u=\eps[U]$. As a graded vector space, using $u$ also for its cohomology class,
\[
 H^*(\SM(1))=\K[u]\oplus\bigoplus_{m\ge1}\K\cdot[\Phi_m],
 \qquad \deg u=1,\quad g(u)=-1 .
\]
Because $u$ has degree $1$ and odd parity, it generates a polynomial subalgebra $\K[u]$, while each $[\Phi_m]$ annihilates every positive-degree class; this determines the full cohomology ring.
\end{proposition}
\begin{proof}
The even subalgebra $W=\langle E_i\rangle$ is the algebra of formal vector fields on the line under $E_i\mapsto 2x^i\dd_x$. The $V_i$ form a parity-reversed copy of its adjoint module, with $[U,V_i]=E_i$. Work first at internal weight zero for $h=E_1/2$. Let $e^i,v^i$ be dual to $E_i,V_i$, and write $[E_i,E_j]=\sum_a f^a_{ij}E_a$. By~\eqref{eq:d},
\[
 du=0,\qquad
 de^a=-\tfrac12\sum_{i,j}f^a_{ij}e^ie^j-uv^a,\qquad
 dv^a=-\sum_{i,j}f^a_{ij}e^iv^j.
\]
Here $u$ commutes with $v^i$ and anticommutes with $e^i$. Write $y^a=-uv^a$, of degree two and even parity. In internal weight zero the original grade is the number of $v$ factors minus the number of $u$ factors. Thus the grade-zero complex is the weight-zero part of the Weil algebra
\[
 \mathcal W=\Lambda(e^i)\otimes\K[y^i],\qquad
 de^a=y^a-\tfrac12\sum_{i,j} f^a_{ij}e^ie^j,\qquad
 dy^a=-\sum_{i,j}f^a_{ij}e^iy^j .
\]
Indeed the monomials with equal numbers of $u$ and $v$ correspond bijectively up to sign to monomials in $e,y$. Since $[E_i, E_j] = 2(j-i) E_{i+j-1}$, for each fixed $a$ the sums in $de^a$ and $dy^a$ run only over $i+j = a+1$ ($0 \le i,j \le a+1$) and are therefore finite. Replacing $y^a$ by $de^a$ is thus an explicit, weight-preserving polynomial automorphism. In these variables the differential pairs each $e^a$ with $de^a$. The degree $-1$ derivation $s$ sending $de^a$ to $e^a$ and $e^a$ to zero satisfies $ds+sd=N$, where $N$ counts factors in these variables. On each component of positive length, $s/N$ is a contracting homotopy. The same argument applies after imposing weight zero.

For $g=-r<0$ left multiplication by $u^r$ identifies grade zero with grade $-r$ up to the degree shift $r$ and the differential sign $(-1)^r$. This accounts for precisely the powers of $u$. For $g>0$ multiplication by $u^g$ identifies grade $g$ in degree $k$ with the weight-zero part of $F^g\mathcal W$ in degree $k+g$, where $F^m$ means at least $m$ factors of $y$. Indeed a monomial of grade $g$ with $m$ factors of $v$ contains exactly $m-g$ factors of $u$. Multiplying by $u^g$ therefore gives the entire indicated filtration piece, with differential sign $(-1)^g$.

Filter $\mathcal W$ by $F^m$. Index the first page by symmetric degree $m$ and exterior degree $p$, so total degree is $2m+p$. The part of $d$ preserving $m$ gives the usual coefficient complex~\cite[\S1.3]{Kh}, with
\[
 E_1(m,p)=H^p(W;\Sym^m W^*),\qquad
 d_r:(m,p)\longrightarrow(m+r,p+1-2r).
\]
Here $W^*$ is the finite-jet dual. The coadjoint action is precisely the formula for $dy^a$, and Cartan homotopy allows the internal weight-zero restriction also on this page. The filtration is finite in every total degree.

For $m=0$ the only terms are one-dimensional at $p=0,3$, by the purely even calculation in Section~\ref{sec:buttin} (rescale $E_i$ by $-2$ there to obtain the present bracket). For $m\ge1$ the only terms are one-dimensional at $p=2,3$ over any field of characteristic zero by Khoroshkin~\cite[Theorems~2.3.20 and 4.2.45]{Kh} for the line. In particular the degree-two coefficient cocycle there is proportional to the $U$-free term of~\eqref{eq:phi} under the module identification above.

For $r\ge2$ a differential drops $p$ by at least three, and its target has $m>0$. Hence no such differential can connect two nonzero terms. Since $\mathcal W$ has only the unit in cohomology, every $d_1:E_1(m,3)\to E_1(m+1,2)$ is an isomorphism. By naturality of the spectral sequence for the filtered inclusion $F^g\mathcal W_{\widetilde g=0}\hookrightarrow\mathcal W_{\widetilde g=0}$, the first page and $d_1$-maps of $F^g\mathcal W_{\widetilde g=0}$ are the same starting at $m=g$, leaving just $(g,2)$. Undoing the shift gives $k=g+2$. Proposition~\ref{prop:SM1-family} gives a representative of that line. Finally the bidegrees exclude products involving any $[\Phi_m]$ and a positive-degree class.
\end{proof}

\section{Reconstructed cocycles and exact verification}\label{sec:examples}

\subsection{The odd-contact superalgebra \texorpdfstring{$\M(1)$}{M(1)}}

For $\M(1)$ (\cite[\S4.1.2]{K}), write $A_i = x^i X$, $B_i = x^i T$, $U_i = x^i TX$, and $V_i = x^i$ (corresponding to $E^1_i, E^2_i, O^1_i, O^2_i$ in~\cite{K}), ordered in that sequence. The element $A_1$ induces the printed grading $(i-1, i, i-1, i)$ on these four families, while the commuting element $B_0 - A_1$ acts diagonally with weights $(0, 0, 2, -2)$. By the weight homotopy principle, all cohomology lies in grade $0$ and has equal numbers of $U$- and $V$-arguments.

The first printed expression for $a^3$ in~\cite[\S4.1.2]{K} evaluates cochains on the cycle $z = B_0 U_0 V_1 - \tfrac{1}{2} B_0 U_1 V_0$. Solving~\eqref{eq:solve} yields the normalized cocycle representative
\[
 \psi = -2\eps[A_0 A_2 B_0] + \eps[A_0 U_1 V_1] - 2\eps[B_0 U_1 V_0].
\]
Indeed, $d\psi = 0$ and $\psi$ evaluates to $1$ on all five cycles listed in~\cite[\S4.1.2]{K}. By contrast, $\dd(A_0 B_0 U_0 V_2) = -2 B_0 U_0 V_1 - 2 A_0 B_0 B_1$, so reading the first printed expression directly as a cochain yields a differential equal to $-2$ on $A_0 B_0 U_0 V_2$.

\begin{proposition}\label{prop:mring}
The cohomology ring of $\M(1)$ is the exterior algebra on the even degree-three class $[\psi]$.
\end{proposition}
\begin{proof}
Use an even coordinate $x$ and an odd coordinate $\theta$. We spell out the known isomorphism $\M(1)\cong W(1|1)$ with the full algebra of formal vector fields. See also Leites and Shchepochkina~\cite{LS}, who denote the polynomial contact algebra by $\mathfrak m(1|2)$. In our coordinates the map is
\[
 \begin{aligned}
 A_i&\longmapsto x^i\dd_x,&
 B_i&\longmapsto x^{i+1}\dd_x+2x^i\theta\dd_\theta,\\
 U_i&\longmapsto 2x^i\theta\dd_x,&
 V_i&\longmapsto x^i\dd_\theta .
 \end{aligned}
\]
Indeed $B_i-A_{i+1}$ supplies the remaining even direction $2x^i\theta\dd_\theta$. Writing $s=i+j$, the contact bracket and the vector-field supercommutator both give
\[
\begin{aligned}
 {}[A_i,A_j]&=(j-i)A_{s-1}, & [B_i,B_j]&=(j-i)B_s,\\
 [A_i,B_j]&=(1-i)A_s+jB_{s-1}, & [U_i,V_j]&=(2-j)A_s+jB_{s-1},\\
 [A_i,U_j]&=(j-i)U_{s-1}, & [B_i,U_j]&=(j-i+1)U_s,\\
 [A_i,V_j]&=jV_{s-1}, & [B_i,V_j]&=(j-2)V_s .
\end{aligned}
\]
Both same-type odd brackets vanish. The map and its inverse are continuous for the jet topologies.

By the equal-rank theorem of Astashkevich and Fuchs~\cite{AF}, in the form stated by Pimenov~\cite[Theorem~C]{P}, the continuous cohomology of $W(1|1)$ over $\C$ is that of the double suspension of $\mathrm{GL}(1,\C)$. This group retracts onto the circle, giving the cohomology of $S^3$. Since each weight block is finite-dimensional and defined over $\mathbb Q$, its cohomology dimension is invariant under field extensions of $\mathbb Q$, so the same dimensions hold over any characteristic-zero field $\K$. The cycle pairing above identifies the positive-degree generator $[\psi]$, which is even of degree three and hence satisfies $[\psi]^2 = 0$.
\end{proof}

\subsection{The grade-zero example for \texorpdfstring{$\SLie(2)$}{SLe(2)}}

For $\SLie(2)$ (\cite[\S3.1]{K}), write $A_{ij}=E_{ij}=jx^iy^{j-1}X-ix^{i-1}y^jY$, $U=XY$ ($O^1$), and $V_{ij}=x^iy^j$ ($O^2_{ij}$). Use lexicographic order on the subscripts within each family, with $A$ before $U$ before $V$. Here the indices must satisfy $i, j \ge 0$ and $i + j > 0$ for both indexed families (since $A_{00} = 0$ and $V_{00} = 1$ vanishes in the quotient $\SLie(2)=\SB(2)/\langle 1\rangle$). Drop any $(0,0)$ bracket output as well.

The element $A_{11} = xX - yY$ acts diagonally with weight $j - i$ on $A_{ij}$ and $V_{ij}$, and weight $0$ on $U$. Combining $g = 0$ with weight $0$ under $A_{11}$ forces both index sums $\sum i$ and $\sum j$ to equal $\#A + \#U$. Solving~\eqref{eq:solve} in degree $5$ yields the normalized cocycle representative
\[
\begin{aligned}
 \eta ={} &\eps[A_{01} A_{02} A_{10} A_{11} V_{20}]
         - \eps[A_{01} A_{02} A_{10} A_{20} V_{11}]
         + \eps[A_{01} A_{02} A_{11} A_{20} V_{10}] \\
         &- \eps[A_{01} A_{10} A_{11} A_{20} V_{02}]
         + \eps[A_{02} A_{10} A_{11} A_{20} V_{01}].
\end{aligned}
\]
Evaluating $\eta$ on the primary expression for $a^5_0$ and on the alternatives labelled (1) and (4) in~\cite[\S3.1]{K} gives $1$, $1$, and $-1$, respectively (each evaluation picks up only the single $U$-free term). Since the homology block is one-dimensional (Table~\ref{tab:checks}), the three cycles span the same line. The final equality ``$= a^5_0$'' on alternative (4) in~\cite[\S3.1]{K} requires a minus sign.

\begin{table}[ht]
\centering
\caption{Exact dimensions and boundary ranks in the finite weight-zero blocks (combining both parities) for the reconstructed examples. For $\SLie(2)$ at $(5,0)$, the $357$-dimensional block splits as $178$ even and $179$ odd chains, with the even subcomplex acyclic. The last column lists the number of nonzero entries of $df$ when each printed expression in~\cite{K} (in the order printed) is interpreted directly as a cochain in the $\eps$ basis.}
\label{tab:checks}
\small
\begin{tabular}{@{}lrrrrl@{}}
\toprule
Algebra & $(k, g)$ & $\dim C_k$ & $\rk \dd_k$ & $\rk \dd_{k+1}$ & Nonzero entries of $df$ \\
\midrule
$\SM(1)$   & $(3, 1)$ & $6$   & $2$  & $3$   & $5,\; 5,\; 4$ \\
$\SM(1)$   & $(4, 2)$ & $11$  & $4$  & $6$   & $10,\; 10,\; 10$ \\
$\M(1)$    & $(3, 0)$ & $13$  & $3$  & $9$   & $9,\; 9,\; 8,\; 9,\; 11$ \\
$\SLie(2)$ & $(5, 0)$ & $357$ & $82$ & $274$ & $25,\; 25,\; 24$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Basis restrictions, singular brackets and odd Poisson variables}\label{sec:sb3}

\subsection{Complete basis for \texorpdfstring{$\SB(3)$}{SB(3)}}

In~\cite[\S3, Step~2]{K}, the basis of $\SB(3) = \ker \Delta$ is listed without index restrictions. Writing $f = x^i y^j z^k$ ($i, j, k \ge 0$), the three indexed families are
\[
 E^2(f) = f_z X - f_x Z, \qquad
 E^3(f) = f_z Y - f_y Z, \qquad
 O^1(f) = f_z XY - f_y XZ + f_x YZ.
\]
In characteristic zero the following list gives a basis on polynomials and a topological basis on formal series.
\begin{enumerate}
 \item $E^1 = XYZ$ and all scalar monomials $O^2(f) = f$;
 \item $O^1(f)$ for all $f \neq 1$ (since $O^1(1) = 0$);
 \item both $E^2(f)$ and $E^3(f)$ for $k \ge 1$;
 \item for $k = 0$, only $E^2_{ij0}$ with $i \ge 1$.
\end{enumerate}
Indeed, at $k = 0$ both $E^2_{ij0}$ and $E^3_{ij0}$ are multiples of $x^a y^b Z$, giving the linear dependence
\[
 x^a y^b Z = -\frac{E^2_{a+1,\,b,\,0}}{a+1}, \qquad
 E^3_{ij0} = \frac{j}{i+1}\, E^2_{i+1,\,j-1,\,0} \quad (j \ge 1),
\]
while $E^2_{0,j,0} = E^3_{i,0,0} = 0$.

Completeness and independence can be checked separately in each odd degree.
\begin{itemize}
 \item Any $\Delta$-closed one-letter element $a X + b Y + c Z$ satisfies $a_x + b_y + c_z = 0$. Integrating $a$ and $b$ in $z$ with zero constant term uniquely determines the $k \ge 1$ combination of $E^2(f)$ and $E^3(f)$, leaving a remainder $c_0(x, y) Z$ spanned by $E^2_{ij0}$ ($i \ge 1$).
 \item Any $\Delta$-closed two-letter element $a XY + b XZ + c YZ$ satisfies $\operatorname{curl}(c, -b, a) = 0$, meaning $(c, -b, a)$ is a gradient. By Euler's identity, a closed polynomial $1$-form whose coefficients are homogeneous of degree $r$ has potential $(xc - yb + za)/(r+1)$, so the two-letter component is spanned by $O^1(f)$ for $f \neq 1$.
 \item A three-letter element $h XYZ$ is $\Delta$-closed if and only if $h$ is constant.
\end{itemize}

\subsection{Singular boundary cases in the \texorpdfstring{$\SB(3)$}{SB(3)} commutator table}

In~\cite[\S3, Step~3]{K}, commutators (2) and (9) contain denominators $n + k - 1$ and $n + k$, which vanish on boundary indices. The Buttin bracket with left odd derivatives resolves both cases.
\begin{itemize}
 \item For $k + n = 1$, commutator (2) becomes
 \[
  [E^2_{ijk}, E^3_{lmn}] =
  \begin{cases}
   -i(j + m)\, x^{i+l-1} y^{j+m-1} Z & \text{if } (k, n) = (0, 1), \\
   m(i + l)\, x^{i+l-1} y^{j+m-1} Z  & \text{if } (k, n) = (1, 0).
  \end{cases}
 \]
 (The second formula is relevant before eliminating the redundant $E^3_{lm0}$ elements.)
 \item For $k = n = 0$, commutator (2) vanishes identically, while commutator (9) becomes
 \[
  [O^1_{ij0}, O^2_{lm0}] = (im - jl)\, x^{i+l-1} y^{j+m-1} Z.
 \]
\end{itemize}
In each formula, terms with zero coefficient are omitted before interpreting exponents, and the remaining $Z$-monomials convert to the basis via $x^a y^b Z = -E^2_{a+1, b, 0}/(a+1)$. Over a field of positive characteristic, any division by a multiple of the characteristic becomes invalid, so the kernel of $\Delta$ and the structure constants must be recomputed directly over that field.

\subsection{Change of odd variables in the Poisson bracket}

In~\cite[\S2, item~3]{K}, with $r=\lfloor m/2\rfloor$ for $m$ odd variables, the real combinations $P_k = \tfrac{1}{2}(X_k - X_{r+k})$ and $Q_k = \tfrac{1}{2}(X_k + X_{r+k})$ leave $\partial_{X_k} f\,\partial_{X_k} g + \partial_{X_{r+k}} f\,\partial_{X_{r+k}} g$ diagonal, with coefficient $1/2$ on each of the two new diagonal terms. Over $\C$ put
\[
 P_k = \frac{1}{\sqrt{2}}(X_k - \mathrm{i} X_{r+k}), \qquad
 Q_k = \frac{1}{\sqrt{2}}(X_k + \mathrm{i} X_{r+k}).
\]
The chain rule now gives
\[
 \partial_{X_k} f\,\partial_{X_k} g+\partial_{X_{r+k}} f\,\partial_{X_{r+k}} g
 =\partial_{P_k} f\,\partial_{Q_k} g+\partial_{Q_k} f\,\partial_{P_k} g,
\]
preserving the overall sign of the Poisson superbracket. (Over $\mathbb Q[\mathrm i]$, one avoids $\sqrt{2}$ by taking $P_k = \tfrac{1}{2}(X_k - \mathrm i X_{r+k})$ and $Q_k = X_k + \mathrm i X_{r+k}$.)

\end{document}